\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The Growth of Schur Numbers},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\sm}{S_{\mathrm{mod}}}
\makeatletter
\newcommand{\linkeditem}[2]{\def\paperlink##1{\href{#2}{##1}}\def\@biblabel##1{[\paperlink{##1}]}\bibitem{#1}}
\makeatother
\title{The Growth of Schur Numbers}
\author{Samuel Korsky}
\date{January 1, 2027}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent We prove that the Schur numbers satisfy $S(k)=k^{\Theta(k)}$, and that the same estimate holds for modular Schur numbers. Our main result is that the chromatic number of the binary projective space $\mathrm{PG}(n-1,2)$ is $\Theta(n/\log n)$, from which the Schur result follows.
\end{abstract}

\section{Introduction}
\label{sec:intro}

A subset of an abelian group is \emph{sum-free} if it contains no solution to $x+y=z$, where $x$ and $y$ need not be distinct. The Schur number $S(k)$ is the largest $n$ for which $[n]=\{1,\ldots,n\}$ can be partitioned into at most $k$ sum-free sets. The modular Schur number $\sm(k)$ is defined in the same way, with the sum taken modulo $n+1$. All logarithms are to base two.

\begin{theorem}\label{thm:main}
There is an absolute constant $c>0$ such that, for all sufficiently large $k$,
\[
k^{ck}\le \sm(k)\le S(k)<e\,k!.
\]
\end{theorem}

Schur's original application~\cite{schur} required only the finiteness of $S(k)$. To recover a theorem of Dickson, take a prime $p>S(d)+1$ and partition $[p-1]$ into cosets of the $d$th powers in $\F_p^\times$. There are at most $d$ cosets, so one contains $a,b,a+b$. Dividing by $a$ gives a solution to $1+x^d\equiv y^d\pmod p$ with $xy\not\equiv0\pmod p$.

Schur proved that
\[
\frac{3^k-1}{2}\le S(k)<e\,k!.
\]
For the lower bound, replace each $a$ in a sum-free coloring of $[n]$ by $3a-1,3a$ in its color. The remaining integers in $[3n+1]$ are all $1$ modulo three, so they can share a new color.

This gives the exact values $1,4,13$ for $k=1,2,3$. For four colors it gives $40$, whereas Baumert's computer search gave $S(4)=44$~\cite[p.~393]{am}. The equality $S(5)=160$ combines a coloring of $[160]$ found by Exoo~\cite{exoo} in 1994 with Heule's proof~\cite{heule} in 2018 that five colors do not suffice for $[161]$.

In 1966, Abbott and Moser~\cite[p.~395]{am} used the gain from $40$ to $44$ to show that $S(k)^{1/k}$ tends to a limit at least $89^{1/4}>3$. They left open whether this limit is finite.

Abbott and Hanson~\cite[Corollary~2.1]{ah} later proved the product inequality
\[
2S(a+b)+1\ge (2S(a)+1)(2S(b)+1).
\]
Thus one extra color at least triples $2S(k)+1$, and four multiply it by at least $89$.

Rowley's templates~\cite{rowley} allow more flexibility by leaving some residue classes free to accommodate an earlier coloring. Using templates, Ageron, Casteras, Pellerin, Portella, Rimmel and Tomasik~\cite{ageron} obtained $S(k+5)\ge 380S(k)+148$, and Masbatin~\cite{masbatin} obtained $S(k+7)\ge 4095S(k)+1750$. The latter raises the base to $4095^{1/7}=3.2812\ldots$. Iterating any one such recurrence gives a fixed exponential base.

In~\cite{korsky} we proved that
\[
\sm(k)\ge 2^{(1/2-o(1))k\sqrt{\log k}},
\]
so the limit of Abbott and Moser is infinite. This still left open whether $S(k)^{1/k}$ grows at least as a fixed positive power of $k$. Theorem~\ref{thm:main} proves this even for $\sm(k)$. Thus both $\log S(k)$ and $\log\sm(k)$ have order $k\log k$. Abbott and Wang~\cite[Problem~I]{aw} conjectured that $\sm(k)=S(k)$ for every $k$. Equality holds for $k\le5$~\cite{sanders}.

There is an equivalent question about triangles. Place $n+1$ vertices at $0,\ldots,n$ and color the edges of the complete graph by length, so $ij$ receives the color of $|i-j|$. The possible triples of side lengths are precisely $x,y,x+y$ with $x,y\ge1$ and $x+y\le n$. Indeed, these are the lengths on $0,x,x+y$. Thus $S(k)+1$ is the largest number of vertices for which a $k$-coloring by lengths can avoid a monochromatic triangle~\cite[p.~396]{am}.

Let $R_k(s)$ be the least $n$ for which every $k$-coloring of the edges of $K_n$ contains a monochromatic $K_s$. Without the restriction on lengths the maximum order for triangles is $r_k=R_k(3)-1$. Put $r_0=1$. In such a coloring without a monochromatic triangle, fix a vertex and partition the others by the color of the edge joining them to it. Each part must avoid that color internally, so has size at most $r_{k-1}$. This gives $r_k\le1+kr_{k-1}$ as in Greenwood and Gleason~\cite{gg}, whence
\[
S(k)+1\le r_k\le k!\sum_{j=0}^k\frac1{j!}<e\,k!.
\]
For unrestricted edge-colorings, OpenAI~\cite[Chapter~9]{openai} proved that $R_k(3)\ge k^{(1/3-o(1))k}$. For cliques of order $s$, Yang and Mao~\cite{ym} obtained $\log R_k(s)=\Theta(ks\log k)$ uniformly for $k\ge2$ and $s\ge3$. Theorem~\ref{thm:main} shows that requiring all edges of a given length to have the same color preserves the order of the logarithm for triangles.

We obtain the growing factor per color by working in $\F_2^n$. Write $\chi_2(n)$ for the fewest colors in a sum-free coloring of $\F_2^n\setminus\{0\}$. This is the chromatic number of $\mathrm{PG}(n-1,2)$, whose points are the nonzero vectors and whose lines are the triples $\{x,y,x+y\}$ of distinct points.

\begin{theorem}\label{thm:binary}
As $n\to\infty$,
\[
\chi_2(n)=\Theta\left(\frac{n}{\log n}\right).
\]
\end{theorem}

coloring by the first nonzero coordinate gives $\chi_2(n)\le n$. Bishnoi, Cames van Batenburg and Ravi~\cite{bvr} asked whether $\chi_2(n)=o(n)$ and proved
\[
(1-o(1))\frac{n}{\log n}\le\chi_2(n)\le\lfloor 2n/3\rfloor+1.
\]
For the lower bound, give the edge $xy$ of the complete graph on $\F_2^n$ the color of $x+y$. The three edge sums of a triangle sum to zero, so $2^n\le r_{\chi_2(n)}\le e\,\chi_2(n)!$. Thus $n\le\chi_2(n)\log n+\log e$.

In~\cite{korsky} we proved $\chi_2(n)\le(2+o(1))n/\sqrt{\log n}$ and asked whether $\chi_2(n)\ll n/\log n$. Theorem~\ref{thm:binary} gives this bound.

In the notation of Bishnoi and Kucheriya~\cite{bk}, let $R_2(2;k)$ be the least dimension $n$ such that every $k$-coloring of $\F_2^n\setminus\{0\}$ is constant on the three nonzero vectors of some two-dimensional subspace. Since $R_2(2;k)\le n$ if and only if $\chi_2(n)>k$, taking $n$ to be a sufficiently small or sufficiently large constant times $k\log k$ gives the following.

\begin{corollary}\label{cor:vector}
We have $R_2(2;k)=\Theta(k\log k)$.
\end{corollary}

Taking $n=R_2(2;k)-1$ in the edge-coloring above gives a second family of examples for $R_k(3)$ on $k^{\Omega(k)}$ vertices. In these examples every translation of $\F_2^n$ preserves all edge colors.

\section{From binary vectors to integers}
\label{sec:digits}

We recall the digit argument of~\cite[Lemma~2.1]{korsky}, which builds on a construction of Abbott and Moser~\cite[pp.~394--395]{am}. One color per digit position will suffice to deal with all the residues that could give rise to carries.

\begin{lemma}\label{lem:digits}
For all positive integers $m$ and $a$,
\[
\sm(m+a\chi_2(m))\ge (3\cdot 2^a-1)^m-1\ge 2^{am}.
\]
\end{lemma}

\begin{proof}
Put $B=2^a$ and $D=3B-1$. Write each nonzero residue modulo $D^m$ as $\sum_{i=0}^{m-1}x_iD^i$, where $-B<x_i<2B$. The allowed digits form a complete residue system modulo $D$, so we can choose them successively starting with $x_0$.

If any digit is at least $B$, use the least such position as the color. Otherwise let $2^j$ be the largest power of two dividing every digit. Since $0<\max_i|x_i|<2^a$, we have $0\le j<a$. Use a disjoint set of colors, giving $x$ the pair consisting of $j$ and the color of the nonzero vector $(x_i/2^j)_{i=0}^{m-1}\pmod 2$ in a fixed sum-free coloring of $\F_2^m\setminus\{0\}$.

Suppose $x+y\equiv z\pmod{D^m}$ is monochromatic. If the digits add exactly up to position $i-1$, then $D$ divides $x_i+y_i-z_i$. As long as all three digits have absolute value less than $B$, this difference has absolute value at most $3(B-1)<D$, so the digits again add exactly. At a common first large digit we would have $1\le x_i+y_i-z_i\le3B-2<D$, a contradiction. In the remaining case all digits add exactly. Dividing by the common $2^j$ and reducing modulo two gives a monochromatic sum in the binary coloring.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Theorem~\ref{thm:binary}]
It remains to bound $\sm(k)$ from below. Put $m=\lfloor k/\log k\rfloor$ and $a=\lfloor(k-m)/\chi_2(m)\rfloor$. Then $a\chi_2(m)\ge k-2m$ since $\chi_2(m)\le m$. For large $k$, Lemma~\ref{lem:digits} and Theorem~\ref{thm:binary} give
\[
\log\sm(k)\ge am\ge (k-2m)\frac{m}{\chi_2(m)}\gg k\log k.\qedhere
\]
\end{proof}

This choice of $m$ also shows what would suffice to determine the leading constant. If $\chi_2(n)\sim n/\log n$, then $\log\sm(k)\sim\log S(k)\sim k\log k$, since $\log m\sim\log k$.

\section{The number of dimensions per color}
\label{sec:iteration}

Suppose that we have a sum-free coloring of $\F_2^m\setminus\{0\}$ with $k$ colors. We can color a nonzero vector in $\F_2^{2m}$ by the position and color of its first nonzero half. This doubles both $m$ and $k$. Our aim is to double $m$ while using very few additional colors.

To see the difficulty, write a vector as $(x,y)$. If $x\ne0$ we would like to use a color of $x$, and if $x=0$ we would like to use a color of $y$ from the same set of colors. The only new way to obtain a monochromatic sum is
\[
(x,y_1)+(x,y_2)=(0,y_1+y_2),\qquad x\ne0.
\]
We shall give $x$ a choice of many colors and use $y$ to decide which to keep. The two occurrences of $x$ have exactly the same choices. We exploit this to recognise possible conflicts on the third vector, without knowing $x$. When we detect one we use an auxiliary color, which we call a \emph{guard}.

A \emph{witness} of length $h$ for a color $a$ is a linear map $\lambda_a:\F_2^m\to\F_2^h$ which is nonzero on every vector of color $a$. For instance, if $\lambda_a(y_1)=\lambda_a(y_2)$, then $y_1+y_2$ cannot have color $a$. This is the linear version of the coordinate projections used in~\cite{korsky}. We allow unused colors and may lengthen witnesses by appending zeros.

\begin{lemma}\label{lem:gain}
Put $J=128$ and $N=2J$. Let $C$ be a sufficiently large absolute power of two. Suppose that $h\ge C$ is a power of two, $m\ge4h$, and $\F_2^m\setminus\{0\}$ has a sum-free coloring with $k$ colors and witnesses of length $h$. Write $R=m/k$ and assume $R\le h/C$. Then for some $m'\ge Nm$ there is a sum-free coloring of $\F_2^{m'}\setminus\{0\}$ with $k'$ colors and witnesses of length $Nh$ such that
\[
\left(1-\frac{2}{h}\right)NR\le\frac{m'}{k'}\le NR,\qquad \log k'\le (J+1)\log k+O(h).
\]
\end{lemma}

The key inequality is $J+1<2J$. We first double the number of dimensions per ordinary color, then add a copy of the doubled construction at each of the next $J-1$ steps. This gives the factor $2J$ up to a small loss. Each step multiplies the number of ordinary colors by at most $k\,2^{O(h)}$, where $k$ is the original number of colors. This accounts for the coefficient $J+1$. To keep the loss small we shall identify almost all the guards with ordinary colors of other copies.

The next two lemmas explain how to choose colors so that the guards suffice. We shall use affine lines to ensure that a guard determines the color it replaces once we know which part of the vector supplied that color.

\begin{proof}[Proof of Theorem~\ref{thm:binary} assuming Lemma~\ref{lem:gain}]
Take $m_0=k_0=4C$. Use the first nonzero coordinate as color and that bit as witness, padded to length $C$. With $h_i=CN^i$ and $R_i=m_i/k_i$, the hypotheses $m_i\ge4h_i$ and $R_i\le h_i/C$ persist under iteration. Thus
\[
R_i\ge N^i\prod_{j<i}\left(1-\frac{2}{h_j}\right)\ge N^i\left(1-\sum_{j\ge0}\frac{2}{h_j}\right)\ge\frac{N^i}{2}.
\]
On the other hand,
\[
\frac{\log k_{i+1}}{h_{i+1}}\le\frac{J+1}{N}\frac{\log k_i}{h_i}+O(1).
\]
Since $J+1<N$, we have $\log k_i=O(h_i)$, so $\log m_i=\log k_i+\log R_i\le C'N^i$ for some $C'$.

For large $n$ take $i$ maximal with $C'N^i\le\log n$. Then $m_i\le n$ and $R_i\gg\log n$. Split a vector of length $n$ into blocks of length $m_i$, padding the last with zeros. coloring by the index and color of the first nonzero block gives the required upper bound
\[
\chi_2(n)\le \left\lceil\frac{n}{m_i}\right\rceil k_i\le\frac{2n}{R_i}\ll\frac{n}{\log n}.\qedhere
\]
\end{proof}

\section{Predicting a sum}
\label{sec:predict}

We use one part of a vector to predict a witness on another part. If too few predictions succeed, the first part lies on a short list determined by the second. This lets us predict in the opposite direction, as in the hat guessing argument of Alon, Ben-Eliezer, Shangguan and Tamo~\cite[Lemma~4.1]{abst} and the Ramsey construction of~\cite[Chapter~9, Lemma~2.2]{openai}. Here we also need to recover the sum of two distinct predictions from the sum of the inputs.

Let $b$ be a sufficiently large multiple of $128$, and put
\[
Q=2^b,\qquad G=\F_2^b,\qquad V=\F_2^{b/128}.
\]
Let $U,W$ be binary vector spaces of dimension at most $d\le bL/1024$. For each $\ell$ in a set $\Lambda$ of size $L$, fix a linear map $\sigma_\ell:W\to G$. An input $a=(z,w)\in U\times W$ consists of a word $z$ from the vector being colored and an auxiliary word $w$ used in Section~\ref{sec:merge}.

\begin{lemma}\label{lem:predict}
There are linear maps $P_\ell:U\to G$ and partial functions $D_\ell:U\times W\to V\setminus\{0\}$ and $f_{\ell,s}:U\times W\to V$, indexed by $\ell\in\Lambda$ and $s\in G^2$, with the following properties.

\textup{(i)} If $D_\ell(z,w)$ is defined, then $P_\ell z\ne0$ and $\sigma_\ell w=0$. If $a_1+a_2+a_3=0$ and $D_\ell$ is defined at all three inputs, then $\sum_{j=1}^3 D_\ell(a_j)=0$.

\textup{(ii)} If $f_{\ell,s}(a)$ and $f_{\ell,s}(a')$ are defined and distinct, then $D_\ell(a+a')$ is defined and
\[
D_\ell(a+a')=f_{\ell,s}(a)+f_{\ell,s}(a').
\]

\textup{(iii)} Fix any targets $v_{\ell,s}\in V$. Say that $\ell$ succeeds on $(z,w)$ if some $s\in G^2$ satisfies $f_{\ell,s}(z,w)=v_{\ell,s}$, with the left side defined. At most $2^{Q^3}$ words $z\in U$ admit even one $w\in W$ for which at least $L/4$ indices fail.
\end{lemma}

\begin{proof}
For each $v\in V$ choose a set $B_v$ of $m_0=Q^{1/8}$ points of $G$. We require all the points to be distinct, with no nonempty set of at most six of them summing to zero. We also require that, for $\eta=Q^{-1/32}$,
\begin{equation}\label{eq:bias}
\left|\frac1{m_0}\sum_{x\in B_v}(-1)^{\xi\cdot x}\right|\le\eta\qquad(v\in V,\ \xi\in G\setminus\{0\}).
\end{equation}
Choose all the points independently and uniformly. For each nonempty set of at most six sample indices the probability that the corresponding points sum to zero is $1/Q$. This includes coincidences of two points. By a union bound and Hoeffding's inequality, the probability of any failure is at most
\[
6(m_0|V|)^6/Q+2Q|V|\exp(-m_0\eta^2/2)=o(1).
\]
Fix such sets $B_v$.

For now let the $P_\ell$ be arbitrary linear maps. For $s=(t,e)$ put
\[
f_{\ell,s}(z,w)=v\qquad\text{if}\qquad P_\ell z\in t+B_v,\quad \sigma_\ell w=e.
\]
Put $D_\ell(z,w)=v+v'$ if $\sigma_\ell w=0$ and $P_\ell z=x+x'$ for some $x\in B_v$ and $x'\in B_{v'}$ with $v\ne v'$. Leave both functions undefined elsewhere.

Each such sum $x+x'$ is nonzero and determines the unordered pair $\{x,x'\}$, since two different representations would give a relation on at most four points. If three such sums add to zero, each point occurs an even number of times, by the condition on six points. The corresponding values of $v$ therefore cancel in pairs. This proves (i). For (ii), adding two inputs with the same $s$ cancels both $t$ and $e$.

We next show that if $A\subseteq G$ has density $\alpha\ge\eta$, a single $t$ makes $A$ meet every $t+B_v$. For uniform $t\in G$ put $X_v(t)=|A\cap(t+B_v)|/m_0$. Then $\E[X_v]=\alpha$ and
\[
\E\left[(X_v-\alpha)^2\right]\le\eta^2\alpha.
\]
Indeed, $X_v$ is the average of the translates of $1_A$ by the points of $B_v$. In the orthonormal basis of characters $t\mapsto(-1)^{\xi\cdot t}$ for the uniform measure on $G$, this averaging multiplies each nonconstant coefficient by the average in~\eqref{eq:bias}. The bound follows from Parseval's identity and $\E[1_A^2]=\alpha$. Hence the probability that any $X_v$ vanishes is at most $|V|\eta^2/\alpha\le |V|\eta<1$.

Fix the targets. For each $\ell,e$ let $A_{\ell,e}$ consist of the points of $G$ outside all the sets $t+B_{v_{\ell,(t,e)}}$ as $t$ ranges over $G$. This set has density less than $\eta$. Otherwise some $t$ would make $A_{\ell,e}$ meet every $t+B_v$, including the one with $v=v_{\ell,(t,e)}$. Thus failure at $\ell$ for $(z,w)$ requires $P_\ell z\in A_{\ell,\sigma_\ell w}$.

Finally choose the $P_\ell$ independently and uniformly among linear maps. Put $r=Q^3$. If (iii) fails, more than $2^r$ exceptional words $z$ exist for one choice of targets, so we can choose $r$ linearly independent ones. Fix such a tuple, one auxiliary word for each member, the targets, and at least $L/4$ failed indices for each member. The images of independent vectors under a uniform linear map are independent and uniform. Thus the probability of all the specified failures is at most $\eta^{rL/4}$. A union bound gives
\[
2^{2dr}\,Q^{LQ^2}\,2^{rL}\,Q^{-rL/128}<1.
\]
The first three factors count the two tuples of words, the target tables and the sets of failed indices. The logarithm of the product divided by $brL$ is at most $1/512+1/Q+1/b-1/128<0$. In particular the exceptional list for a given table covers all choices of $w$ at once.
\end{proof}

\section{Choosing colors by affine lines}
\label{sec:select}

We now decide which of the colors available on $x$ to keep on $(x,y)$. Arrange the choices in a rectangular array, marking the available colors. At each position we are also given a pair of words from $y$ and the auxiliary variables. We want to keep many marks in one row. If two arrays of words lead us to keep the same mark, we need a condition on their sum that tells us when to use a guard.

Retain the notation and maps of Lemma~\ref{lem:predict}. Let $\mathbb K$ be a field of order $B$, and fix any total order on its elements. The rows are indexed by $q\in\mathbb K$ and the columns by $r\in[H]$. At each position $(q,r)$ the possible colors have indices $i$ in a set $I\subseteq\mathbb K$. We also take $\Lambda\subseteq\mathbb K$, with $L\ge B/1024$. Fix linear maps $\rho_i:U\to V$ for $i\in I$.

\begin{lemma}\label{lem:select}
Let $M,H$ be positive integers with $M\le B$, and let $M^{-1/4}\le\delta\le Q^{-8}$. Mark at least $\delta BHM$ triples $(q,r,i)$, with at most $M$ marks at any position $(q,r)$. For each such set of marks there is a rule which, given an array $a=(a_{qr})$ with $a_{qr}=(z_{qr},w_{qr})\in U\times W$, selects at least $\delta^4HM$ marks in a single row.

Suppose two arrays select the same mark $(q,r,i)$ from the same set of marks. Write $a=(z,w)$ for their entrywise sum. If $z_{q'r}=0$ for all $q'>q$ and $\rho_i(z_{qr})\ne0$, then for some $p<q$ and $\ell\in\Lambda$,
\begin{equation}\label{eq:guard}
i=pq+\ell,\qquad D_\ell(a_{pr})=\rho_i(z_{qr}).
\end{equation}
Here and below an equality involving a partial function requires that it be defined.
\end{lemma}

\begin{proof}
We choose an earlier row $p$ using only the marks. Using $p$ as a slope spreads the later marks over many intercepts $\ell$. Also, a fixed pair $(p,\ell)$ determines a unique index $i$ at each later row $q$.

Since each column has at most $BM$ marks, at least $\delta H/2$ columns have at least $\delta BM/2$ marks each. In each such column take the shortest final segment of rows containing at least $\delta BM/8$ marks. It contains at most $\delta BM/8+M$ marks, leaving at least $\delta BM/4$ before the segment. Since a position has at most $M$ marks, at least $\delta B/8$ earlier rows have at least $\delta M/8$ marks each.

Regard the marks in the final segment of this column as points $(q,i)$ of $\mathbb K^2$. Choose $p,\ell$ independently and uniformly in $\mathbb K$ and let $X$ count the points on $i=pq+\ell$. Each point lies on the line with probability $1/B$. Two points with different first coordinates determine a unique such line, and two different points with the same first coordinate cannot both lie on it. Thus
\[
\mu=\E[X]\ge\delta M/8,\qquad \E\left[(X-\mu)^2\right]\le\mu.
\]
Call a line good if it contains at least $\delta M/16$ of these points. By Chebyshev's inequality the probability that the line is bad is at most $4/\mu\le32/(\delta M)$. Consequently the number of slopes $p$ with more than $L/2$ bad intercepts in $\Lambda$ is at most
\[
\frac{64B^2}{\delta ML}<\frac{\delta B}{16},
\]
since $L\ge B/1024$ and $\delta^2 M\ge Q^{16}$. This leaves at least $\delta B/16$ earlier rows with at least $\delta M/8$ marks and $L/2$ or more good intercepts. Averaging over rows gives a single $p$ with these properties in at least $\delta^2H/32$ columns.

Fix such a column $r$. For each good $\ell\in\Lambda$ partition the marks of the final segment on $i=pq+\ell$ as evenly as possible into $Q^2$ parts indexed by $s\in G^2$. The lines are disjoint and each part has at least $\delta M/(32Q^2)$ marks. Fix all these partitions before seeing the words.

Once the words are given, take as $v_{\ell,s}$ a most frequent value of $\rho_i(z_{qr})$ among the marks of part $s$ on line $\ell$. Fill in unused targets with zero. Throughout the proof we break ties by fixed orders.

Suppose first that at least $L/4$ good intercepts succeed on $a_{pr}$ in the sense of Lemma~\ref{lem:predict}(iii). For each of them choose one successful $s$ and retain the marks in its part attaining $v_{\ell,s}$. Since $|V|\le Q$, the number of marks retained in later rows is at least
\[
\frac{L}{4}\cdot\frac{\delta M}{32Q^2}\cdot\frac1Q\ge \frac{\delta BM}{Q^4}.
\]

Otherwise at least $L/4$ good intercepts fail. By Lemma~\ref{lem:predict}(iii), $z_{pr}$ belongs to a list of at most $2^{Q^3}$ words determined by the marks and the later $z$'s in this column alone. We use this list to guess the values $\rho_i(z_{pr})$ at the $m_r\ge\delta M/8$ marks in row $p$ of the column.

We can fix one guess per mark so that at least $m_r/(2Q)$ guesses are correct for every word on the list. Indeed, choose the guesses independently and uniformly in $V$. For each fixed word the expected number of correct guesses is $m_r/|V|\ge m_r/Q$. By the Chernoff bound the probability of falling short for any word on the list is at most
\[
2^{Q^3}\exp(-m_r/(8Q))<1,
\]
since $\delta M\ge Q^{24}$. Use the first system of guesses that works for the whole list and retain the correctly guessed marks in row $p$.

If at least half the chosen columns give marks at $p$, select all these marks. Otherwise take a row containing the most retained later marks. In the second case we lose at most a factor of $B$ by averaging over the rows. Either way the number selected is at least
\[
\frac{\delta^2H}{64}\min\left\{\frac{\delta M}{16Q},\frac{\delta M}{Q^4}\right\}
=\frac{\delta^3HM}{64Q^4}\ge\delta^4HM.
\]

It remains to check~\eqref{eq:guard}. The two arrays use the same $p$ and the same partitions. If the shared mark is at $p$, the hypothesis on the sum says that the two arrays agree in all later $z$'s in column $r$. They therefore use the same list and the same guesses. Both guesses at the shared mark were correct, so the witness on the sum is zero, contrary to hypothesis.

If the shared mark is later than $p$, it lies in the same part $s$ of the same line in both arrays. The two values of $f_{\ell,s}$ at position $(p,r)$ are the two witness values at the mark. They differ because the witness on the sum is nonzero. Lemma~\ref{lem:predict}(ii) now gives~\eqref{eq:guard}.
\end{proof}

\section{Sharing colors}
\label{sec:construct}

We now prove Lemma~\ref{lem:gain}. In this section we carry out the $J$ steps that increase the number of dimensions per ordinary color. In Section~\ref{sec:merge} we account for the guards.

Fix the coloring of $\F_2^m\setminus\{0\}$ in Lemma~\ref{lem:gain} and denote its witnesses by $\lambda_c$, $c\in[k]$. Set
\[
b=Nh,\qquad Q=2^b,\qquad \delta_0=Q^{-8},\qquad \delta_{j+1}=\delta_j^4\quad(0\le j<J).
\]
Put $M=\delta_J^{-4}$, $K=Mk$ and $L=K/(2N)$. The choice of $M$ lets us apply Lemma~\ref{lem:select} with every $\delta_j$. Since $J$ is fixed, $\log M=O(h)$. Also $M$ is divisible by $2h$ and $2N$.

Take $B$ to be the least power of two at least $K$ and fix a field $\mathbb K$ of order $B$ with an arbitrary total order. Identify $I=[M]\times[k]$ with a subset of $\mathbb K$. Take $\Lambda=[M/(2N)]\times[k]\subseteq I$, so $|\Lambda|=L\ge B/1024$.

Our arrays have several layers. Each layer contributes an $M$-tuple of vectors in $\F_2^m$ at each position. If the tuples at a position are $x^{(1)},\ldots,x^{(n)}$, the witness for its ordinary color $i=(s,c)\in I$ is
\begin{equation}\label{eq:ordinary}
\bigl(\lambda_c(x^{(1)}_s),\ldots,\lambda_c(x^{(n)}_s)\bigr).
\end{equation}
If a witness is nonzero, it remains nonzero when we add further layers.

We need two instances of~\eqref{eq:ordinary}. On two layers, it gives maps $\rho_i:U\to V$, where $U=(\F_2^m)^{2M}$ and $V=\F_2^{2h}$. To apply $\rho_i$ to a single layer, append a zero layer.

At the end we shall have $N$ layers. Divide $[M]$ into $2N$ consecutive intervals of equal size. On any one interval the data in the $N$ layers form a word in $W=(\F_2^m)^{M/2}$. Numbering the entries within the interval from $1$ to $M/(2N)$, formula~\eqref{eq:ordinary} gives the same $L$ maps $\sigma_\ell:W\to G$ on every interval, where $\ell\in\Lambda$ and $G=\F_2^{Nh}$. We shall use these ordinary witnesses to decide when the corresponding guards are allowed.

Since $N=256$, the dimensions of $V$ and $G$ are $b/128$ and $b$. Moreover,
\[
\frac{\max\{\dim U,\dim W\}}{bL}=\frac{2Mm}{Nh\cdot Mk/(2N)}=\frac{4R}{h}\le\frac4C\le\frac1{1024}.
\]
We may therefore fix the maps of Lemma~\ref{lem:predict} for these $\sigma_\ell$.

The data of an input form an ordered product of binary vector spaces, called blocks. Each family of guards is attached to a single block and has its own linear map from that block to $U$, with value denoted by $z$. It also has a separate auxiliary word $w\in W$. The guard indexed by $\ell$ in this family can be used only when
\begin{equation}\label{eq:zero}
P_\ell z\ne0,\qquad \sigma_\ell w=0.
\end{equation}
For now we regard the auxiliary words as additional variables. An input is \emph{admissible} if its data are nonzero and all auxiliary words attached to blocks strictly before the first nonzero block vanish. There is no restriction at the first nonzero block or later.

We may offer several colors on an input. We require the set of inputs offered any given color to be sum-free in the product of the data and auxiliary spaces. At the end we can keep just one color per input. All choices of offers are deterministic.

\begin{lemma}\label{lem:stages}
Let $0\le j\le J$ and $H\ge1$. Put $n_0=1$ and $n_j=2j$ for $j\ge1$. There is an array with rows $u\in\mathbb K^j$, columns $r\in[H]$ and $n_j$ layers, whose data have dimension
\[
(1-1/h)B^jHn_jMm.
\]
Stage zero has one block and one layer. Stage $j\ge1$ has $j$ blocks, each giving two layers. All entries are linear functions of their respective blocks.

Each position has ordinary colors $(u,r,i)$ for $i\in I$, witnessed by~\eqref{eq:ordinary}. At each position there are no guard families at stage zero, one at stage one, and at most two per block at every later stage.

Every admissible input is offered either a guard or at least $\delta_jHM$ ordinary colors in a single row, with at most $M$ offers at any one position. All color classes are sum-free and every guard satisfies~\eqref{eq:zero}.
\end{lemma}

\begin{proof}
At stage zero we want many of the $HM$ entries in $\F_2^m$ to be nonzero on every nonzero input. Take a uniform random linear map from a space of dimension $(1-1/h)HMm$ to $(\F_2^m)^{HM}$. The image of a fixed nonzero input is uniform. A union bound over these inputs and all sets of $(1-1/(2h))HM$ entries which might vanish gives a failure probability of at most
\[
2^{(1-1/h)HMm}\,2^{HM}\,2^{-(1-1/(2h))HMm}=2^{HM-HMm/(2h)}<1,
\]
since $m\ge4h$. Thus we can take an injective map for which every nonzero image has at least $HM/(2h)$ nonzero entries. For each such entry $s$ in column $r$, offer the color indexed there by $(s,c)$, where $c$ is the original color of that entry. Each color class is sum-free by projection, and $1/(2h)\ge\delta_0$.

Suppose $j<J$ and the construction is available at stage $j$ for every number of columns. To pass to stage $j+1$, take an array $X$ of stage $j$ with $BH$ columns, indexed by $(q,r)\in\mathbb K\times[H]$. For each $q$ we need a second array $Y_q$ with $B^j$ rows, $H$ columns and just one block.

If $j=0$, take $Y_q$ of stage zero. If $j\ge1$, take $B^{j-1}$ disjoint copies of stage one with $H$ columns. Stack their rows, including the copy index in the row index, and treat their data together as one block. On nonzero data use the offers of the first copy with nonzero data. This works for arbitrary auxiliary words since a stage one array has only one block. The array $Y_q$ has two layers in this case.

Use independent data for $X$ and all the $Y_q$. Put the $Y_q$ together in one new block after the blocks of $X$. In the first step only, combine $X$ and the new block into a single block. This is possible because at stage zero $X$ has no guards or auxiliary words.

At row $(q,u)$ and column $r$ concatenate the layers at $(u,(q,r))$ of $X$ with those at $(u,r)$ of $Y_q$. The two old colors with index $i$ now correspond to one color,
\[
\underbrace{(u,(q,r),i)}_{X}\quad\longrightarrow\quad
\underbrace{((q,u),r,i)}_{\text{new color}}\quad\longleftarrow\quad
\underbrace{(u,r,i)}_{Y_q}.
\]
The first step gives two layers and every subsequent step adds two. Adding the dimensions of the independent data gives the stated dimension. The witness~\eqref{eq:ordinary} includes both old witnesses.

Keep all inherited guard families distinct and add one new family at each position, attached to the new block. For fixed $u$, write $z_{qr}$ for the layers at $(u,r)$ of $Y_q$, padded to two layers if necessary, and $w_{qr}$ for the auxiliary word of the new family at $((q,u),r)$. Thus $a_{qr}=(z_{qr},w_{qr})$ is an array as in Lemma~\ref{lem:select}. The new block has one new family per position and inherits one from $Y_q$ if $j\ge1$.

Write $x$ for the data of $X$ and $y_q$ for the data of $Y_q$. If $x\ne0$ use $X$ to obtain offers. If $x=0$ use $Y_q$ for the last $q$ with $y_q\ne0$. The chosen input is admissible in either case. In particular, when $x=0$ all auxiliary words of $X$ vanish. If we obtain a guard, offer that guard. Its color class remains sum-free by projection. For ordinary offers we proceed as follows.

If $x\ne0$, let $u$ be the common row of the offers in $X$. Mark $(q,r,i)$ for every offer $(u,(q,r),i)$. There are at least $\delta_jBHM$ marks, at most $M$ per position. Apply Lemma~\ref{lem:select} with $\delta=\delta_j$ to the array $a$ for this $u$. For each selected mark offer $((q,u),r,i)$. The selections lie in a single row $q$ and their number is at least $\delta_j^4HM=\delta_{j+1}HM$.

If $x=0$, let $u$ be the common row of the offers in $Y_q$. Transfer each offer $(u,r,i)$ to $((q,u),r,i)$. There are at least $\delta_{\min\{j,1\}}HM\ge\delta_{j+1}HM$ such offers. If for any of them there are $p<q$ and $\ell\in\Lambda$ with
\[
i=pq+\ell,\qquad D_\ell(a_{pr})=\rho_i(z_{qr}),
\]
replace all offers by the guard $\ell$ of the new family at $((p,u),r)$, choosing one possibility if there are several. This guard satisfies~\eqref{eq:zero} by Lemma~\ref{lem:predict}(i). In particular, the test on $(0,y)$ is independent of any representation of $(0,y)$ as a sum.

We check sum-freeness first for an ordinary color $((q,u),r,i)$. Suppose three inputs offered this color sum to zero. Three offers from $X$, or three from $Y_q$, contradict sum-freeness in the corresponding old array. Exactly one nonzero $x$ is impossible. Thus two offers come from $X$ and the third comes from $Y_q$.

The two inputs to $X$ agree, including all auxiliary words, since the third has zeros there. They therefore give the same set of marks. On their sum, the data $y_{q'}$ vanish for $q'>q$, and $\rho_i(z_{qr})$ is nonzero because it is the witness of the offer in $Y_q$, padded if necessary. The new words $a_{q'r}$ are linear in the full input. Lemma~\ref{lem:select} therefore gives~\eqref{eq:guard} on the third input, so its offers would have been replaced by a guard.

Finally suppose three inputs offered the same new guard sum to zero. They have the same $p,u,r,\ell$, but their last indices $q$ with $y_q\ne0$ may differ. The three values $D_\ell(a_{pr})$ are nonzero and sum to zero by Lemma~\ref{lem:predict}(i). The largest of the three indices $q$ must occur at least twice, since the data in that $Y_q$ sum to zero.

If it occurs twice, the two nonzero data vectors there agree. The formula $i=pq+\ell$ fixes the same $i$ for both. Hence their values of $\rho_i(z_{qr})$ agree and cancel, forcing the third value of $D_\ell$ to be zero. If it occurs three times, all three inputs to $Y_q$ were offered the same ordinary color $(u,r,i)$ before replacement. This contradicts sum-freeness in $Y_q$ and completes the induction.
\end{proof}

\section{Reusing the guards}
\label{sec:merge}

Two sum-free sets can share a color if there are linear maps $\pi,\sigma$ to the same space such that $\pi$ is nonzero and $\sigma$ vanishes on the first set, while $\pi$ vanishes and $\sigma$ is nonzero on the second. In a mixed triple one of the maps would be nonzero exactly once. The union is therefore sum-free, and $\pi+\sigma$ is a witness for it.

\begin{proof}[Proof of Lemma~\ref{lem:gain}]
Apply Lemma~\ref{lem:stages} with $j=J$ and $H=1$. Add unused guards so that there are exactly two families per position per block. Recall that each position has $N$ layers. Its $K$ ordinary colors split into $2N$ lists of $L$ colors, one list for each interval of $[M]$. The witnesses of a list are precisely $\sigma_\ell w$, $\ell\in\Lambda$, for the word $w$ of data on that interval.

We shall use several independent copies of the data. Each guard family in one copy will take its auxiliary word from an interval in another copy, except in the last generation. By~\eqref{eq:zero}, using a guard forces the corresponding ordinary witness in the other copy to vanish. We order the blocks so that the converse vanishing condition holds as well.

Put $t=\log h$. Start with a batch of $N^t$ copies. In a batch of $A$ copies, list the first blocks of all $A$ copies, then the second blocks, and so on. Immediately after the blocks of index $j$ insert a child batch $\mathcal B_j$ of $A/N$ new copies. Writing $X_j^{(a)}$ for block $j$ of copy $a$, the order is
\[
X_1^{(1)},\ldots,X_1^{(A)},\quad\mathcal B_1,\quad X_2^{(1)},\ldots,X_2^{(A)},\quad\mathcal B_2,\quad\ldots,\quad X_J^{(1)},\ldots,X_J^{(A)},\quad\mathcal B_J.
\]
Order each child batch in the same way, finishing it before continuing with the parent. The initial batch is generation zero. Make no insertions in generation $t$, where each batch consists of one copy.

For each block index of a parent batch and each position, there are $2A$ guard families to consider. At the same position the corresponding child batch supplies
\[
\frac{A}{N}\cdot 2N=2A
\]
lists of ordinary colors. Pair the families and lists bijectively and set each auxiliary word equal to the interval data of its assigned list. Set the auxiliary words of generation $t$ to zero. All auxiliary words are now linear functions of the full data.

On a nonzero input find the first nonzero block in the overall order and use the offers of the copy containing it. This is an admissible input for that copy. Indeed, for each earlier block of the same copy the entire child batch supplying its auxiliary words has already occurred, so all those words vanish. With the colors of different copies still distinct, each color class is sum-free since the map to the local data and auxiliary words is linear.

For each paired family and list, identify guard $\ell$ with the ordinary color at index $\ell$ in the list. These identifications are disjoint pairs. Put $\pi=P_\ell z$ for the guard and $\sigma=\sigma_\ell w$ for the ordinary witness. On uses of the guard, $\pi\ne0$ and $\sigma=0$ by~\eqref{eq:zero}. On uses of the ordinary color, $\sigma\ne0$ and the parent block supporting $\pi$ is zero since it precedes the entire child batch. The observation at the start of this section gives a sum-free color class with witness $\pi+\sigma$ of length $b=Nh$. Unpaired ordinary colors retain their witnesses and unpaired guards use $P_\ell z$.

Each batch of $A$ copies gives rise to $JA/N=A/2$ copies in the next generation. Thus the total number $A_*$ of copies is between $N^t$ and $2N^t$, and at most a fraction $2^{-t}=1/h$ of them are in the last generation. Only their guards require separate colors. Each copy has $B^JK$ ordinary colors and $2JB^JL=B^JK/2$ guards. Keeping one offer per input gives a coloring with
\[
m'=(1-1/h)A_*B^JNMm,\qquad A_*B^JK\le k'\le(1+1/h)A_*B^JK.
\]
Since $K=Mk$, we have $m'\ge Nm$ and
\[
(1-2/h)NR\le\frac{1-1/h}{1+1/h}NR\le\frac{m'}{k'}\le NR.
\]
Finally $B<2Mk$, $\log M=O(h)$ and $\log A_*=O(\log h)$, so
\[
\log k'\le\log A_*+J\log B+\log K+1\le(J+1)\log k+O(h).\qedhere
\]
\end{proof}

\end{document}